\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amssymb,booktabs,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\makeatletter\@removefromreset{theorem}{section}\makeatother

\title[Linear altitude of hypercubes]{Linear altitude of hypercubes by loop erasure and two passes of averaging}
\author{Philip Youssef}
\urladdr{https://orcid.org/0009-0006-8507-2282}
\date{1 January 2027}

\begin{document}

\begin{abstract}
The altitude $f(G)$ of a graph $G$ is the largest $\ell$ such that every ordering of the edges of $G$ contains a path with $\ell$ edges along which the edges increase. We prove that every subgraph $G$ of a hypercube has altitude at least $\bar d/20$, where $\bar d$ is the average degree of $G$. For the $d$-dimensional cube $Q_d$ this gives $d/20\le f(Q_d)\le\lceil 3d/4\rceil$, where the upper bound was proved by Kulamarva and, earlier, in a Lean development by Caleshu. So $f(Q_d)=\Theta(d)$, which answers a question of Kulamarva. Earlier lower bounds, due to De Silva, Molla, Pfender, Retter and Tait, are of order $d/\log d$. Their argument still gives more than $d/20$ for $d$ up to about $4\cdot10^7$. The proof follows a lazy random walk that may cross each edge only at the time of that edge, erases its loops, and bounds the expected loss by combining the probabilities of visiting a vertex before and after a given step. The argument extends to subgraphs of Cartesian products of forests and, with a weaker constant, to graphs with a suitable level structure. It also gives a deterministic polynomial-time algorithm that finds a path of the guaranteed length.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Background}
Order the edges of a finite graph $G$ in any way. How long a path must there be whose edges appear in increasing order? The largest length that is guaranteed for every ordering is called the \emph{altitude} of $G$ and is written $f(G)$. Chv\'atal and Koml\'os \cite{CK} asked for the altitude of the complete graph $K_n$ in 1971, and Graham and Kleitman \cite{GK} proved early bounds. Buci\'c, Kwan, Pokrovskiy, Sudakov, Tran and Wagner \cite{BKPSTW} proved the lower bound $n^{1-o(1)}$ for $K_n$.

For the hypercube $Q_d$, the graph on binary strings of length $d$ in which strings that differ in one place are adjacent, De Silva, Molla, Pfender, Retter and Tait \cite[Theorem~5]{DMPRT} proved
\[
  \frac{d}{\log_2 d}\le f(Q_d)\le d\qquad(d\ge2).
\]
Kulamarva \cite{Kulamarva} recently disproved the conjecture that $f(Q_d)=d$, by an ordering of $Q_4$ with no increasing path of length four. Products of this example give $f(Q_d)\le\lceil3d/4\rceil$. The same bound, in the form $d-\lfloor d/4\rfloor$, was posted with a Lean proof on 26 November 2026 in the repository \cite{Caleshu}, using another ordering of $Q_4$ and the same product argument. The concluding remarks of \cite{Kulamarva} ask whether $f(Q_d)$ grows linearly. We show that it does.

\subsection{Results}
All graphs are finite and simple and have at least one vertex. A path has distinct vertices, and its length is its number of edges. It is \emph{increasing} if its edges, read in one of the two directions, occur in strictly increasing order. Thus $f(G)$ is the minimum, over all edge orders, of the maximum length of an increasing path.

\begin{theorem}\label{thm:cube}
Every subgraph $G$ of any hypercube, of average degree $\bar d=2|E|/|V|$, satisfies $f(G)\ge \bar d/20$. In particular
\[
  \frac{d}{20}\le f(Q_d)\le\left\lceil\frac{3d}{4}\right\rceil .
\]
Moreover $\lim_{d\to\infty} f(Q_d)/d$ exists and lies in $[1/20,3/4]$.
\end{theorem}

The upper bound is that of \cite{Caleshu} and \cite{Kulamarva}. The limit follows from the subadditivity $f(Q_{a+b})\le f(Q_a)+f(Q_b)$ in \cite[Theorem~4]{Kulamarva}: order the edges of one factor first and those of the other factor second, using a minimizing order in each copy. The two parts of an increasing path are then paths within their copies. Splitting $d$ into blocks of a fixed size and a bounded remainder shows that the limit exists and equals the infimum of $f(Q_d)/d$.

The constant $1/20$ is not optimized, and we do not know the value of the limit. The older bound $d/\log_2d$ is larger for $d<2^{20}$. The argument behind it gives more: by \cite[Lemma~3]{DMPRT} and the count of edges inside a vertex set of a cube used there, $f(Q_d)\ge k$ whenever $k\log_2k-k+1<d$, and this exceeds $d/20$ for $d$ up to about $20\cdot2^{21}\approx4\cdot10^7$. Theorem~\ref{thm:cube} is a statement about the order of growth.

Theorem~\ref{thm:cube} is a case of a more general statement. Fix an integer $C\ge1$. Suppose that for every vertex $x$ the vertices of its component have nonnegative integer \emph{levels} with the following properties.
\begin{enumerate}
\item Only $x$ is at level zero, and every edge joins consecutive levels.
\item A vertex at level $r>0$ has at most $Cr$ neighbors in the level below it.
\end{enumerate}

\begin{theorem}\label{thm:general}
Under these assumptions $f(G)\ge \bar d/(20C)$. Given the edge order, the levels and $C$, a path of at least this length can be found in deterministic polynomial time.
\end{theorem}

On a cube take the Hamming distance from $x$ as the level. The $r$ differing coordinates give at most $r$ neighbors one level down, even if some edges are missing. So Theorem~\ref{thm:general} with $C=1$ implies the lower bound in Theorem~\ref{thm:cube}. The same $C=1$ applies to any subgraph of a Cartesian product of forests, with the sum of the distances in the factors as the level, because each differing coordinate has only one step toward its root. More generally, products of bipartite graphs of maximum degree at most $C$ satisfy the assumptions, and so do their subgraphs. The level may be measured in the ambient product.

\subsection{Method}
The proof of the earlier lower bound controls how many edges can lie inside a small set of vertices. We use instead the number of neighbors of a vertex in the level below it. A random walk moves only along the edge that is currently presented, so its moves form an increasing trail. The only obstacle is that the trail may revisit vertices. We erase its loops and charge each erased edge to a vertex that the walk visits both before and after crossing that edge. The probabilities of these visits are computed by one averaging pass forward in time and one backward, and two weighted sums of squares control both passes.

\section{A walk and a charge for erasing loops}

Write \(n=|V|\). Start uniformly on \(V\). Scan the edges in order. If standing at either endpoint of the current edge, move across with probability \[p=\frac1{16C},\] independently at each opportunity. The position remains uniform at every step, since each transition matrix is doubly stochastic. The expected number of moves is \(p\bar d\). After suppressing waiting, these moves form an increasing trail. Repeated vertices are the only problem.

Mark a move once for each vertex \(x\) \textbf{different from both endpoints} which the walk visits both before and after that move. Denote the total number of marks by \(K\) and the number of moves by \(M\). The trail contains an increasing path of length at least \[M-2K .                                \tag{1}\] To see this, keep erasing a shortest portion between equal vertices of the current trail until no repetition remains. Each removed portion is a simple cycle. It has length \(k\ge4\) because levels give a bipartition and no edge repeats. Each of its \(k-2\) internal moves was marked in the original walk by the repeated vertex. To see why gaps cause no difficulty, retain the original time label on each edge. Erasure splices equal vertices, so the remaining ordered edges still form a trail. At each deletion the earliest edge of the cycle started at the repeated vertex and the last ended there. Every internal edge therefore has that vertex strictly on both sides in the original time order. Since each deleted edge loses its label permanently, a later cycle cannot reuse the same mark. Finally \(k\le 2(k-2)\), so at most \(2K\) moves disappear.

Fix a vertex \(x\) and an edge \(uv\) not incident to it. Denote by \(F_u\) the probability, conditional on being at \(u\) immediately before the edge is scanned, that the walk has visited \(x\). Denote by \(G_v\) the probability of visiting \(x\) in the future if at \(v\) immediately after this step. Use the analogous notation with \(u,v\) exchanged. The contribution of this edge to the expected marks for \(x\) is \[\frac pn(F_u G_v+F_v G_u).                     \tag{2}\] For example, write \(X_i\) for the position after scanning edge \(i\). Generate an independent coin for every edge, even when the walk is elsewhere. The event \(X_{i-1}=u\) has probability \(1/n\) and depends only on the start and the earlier coins. On this event the traversal to \(v\) needs a fresh coin of probability \(p\). Once it succeeds, a future visit depends only on \(v\) and the later coins, independently of the prefix that reached \(u\). The product is \(F_u(p/n)G_v\). Reversing the direction gives the second term. Neither endpoint is \(x\), so neither part counts the traversal itself.

The \(F\) values can be computed by a forward pass. Initialize \(F_x=1\) and every other value to zero. On each edge replace the values at its endpoints by their convex combinations with weights \(1-p\) on the old value and \(p\) on the other, keeping the value at \(x\) fixed at one. For the step matrix \(P_i\), Bayes' rule gives \(\Pr(X_{i-1}=a\mid X_i=b)=(1/n)P_i(a,b)/(1/n)=P_i(b,a)\). Given \(X_{i-1}=a\), the coin does not change the probability of an earlier visit to \(x\). Thus at \(b\ne x\) the new value averages the old ones against row \(b\) of \(P_i\). At \(x\) the visit is certain. The \(G\) values are computed by the identical rule in reverse edge order. Both passes use the value just before the update in their own direction. Edges outside the component of \(x\) contribute zero.

\section{How far the visit probabilities spread}

We analyze one pass on the component of \(x\). Let \(D\) be the degree of \(x\) and assume \(D>0\). For each vertex \(v\ne x\) let \(m_v\) be the maximum of its values over the entire pass and let \(r_v\) be its level. Put \[W_1=\sum_{r_v=1}m_v^2,\qquad W_2=\sum_{r_v\ge2}r_v m_v^2.\] Orient each edge away from level zero for notation only. On an edge \(uv\) away from \(x\) (neither endpoint equal to \(x\)), use \(r=r_v=r_u+1\ge2\), write \(a,b\) for the respective values just before its update, and put \(\Delta=a-b\). Define \[E_* = \sum_{uv} r^2\Delta^2\] over all these edges. The level condition gives the basic count \[\sum_{uv} m_v^2\le C W_2 .                        \tag{3}\] It counts each edge only once, at its higher end.

\begin{lemma}\label{lem:pass}
Each pass satisfies
\[
 W_2\le \frac D{100 C^2},\qquad E_*\le \frac{16 D}{25C}. \tag{4}
\]
\end{lemma}

\subsection{Two ways of accounting for an update}

At an edge from \(x\) to \(v\), let the old value at \(v\) be \(b\) and the increase \(s=p(1-b)\). We have \(b+s\ge p\), \(s\le p\) and \(m_v\ge b+s\). Hence \[(b+s)^2-b^2=s(2(b+s)-s)\le p(2m_v-p).\] Summing these changes of squares over root edges costs at most \[2p\sqrt{D W_1}-p^2D                       \tag{5}\] by Cauchy--Schwarz. Each neighbor is touched by the root just once. Level one can contain additional vertices.

On an edge \(uv\) away from \(x\), the new values are \(a-p\Delta,b+p\Delta\). Consider first the running maxima, counting a maximum at level \(r\) with weight \(r\) on its square. Only the endpoint whose value rises can increase its maximum. If \(b\) rises, its squared increase is at most \(2p m_v|\Delta|\) since its new value is at most \(m_v\). If \(a\) rises its new value is at most \(b\le m_v\), giving the same bound. Both weights are at most \(r\). Therefore (3), (5) and Cauchy--Schwarz give \[W_1+W_2\le 2p\sqrt{D W_1}-p^2D+2p\sqrt{E_* C W_2}.         \tag{6}\]

For a second estimate use current values \(F_v\) instead of maxima, and weights \(w_r=r(r+1)/2\). The potential \(\sum_{v\ne x}w_{r_v}F_v^2\) starts at zero, stays nonnegative and receives the same bound (5) at root edges since \(w_1=1\). Its change on \(uv\) divided by \(p\) is \[\begin{aligned}
  2r b\Delta-\{r(r-1)-p r^2\}\Delta^2
   &\le 2r m_v |\Delta|-(1/2-p)r^2\Delta^2 .
\end{aligned}\] Here the difference of the two weights is \(r\), their sum is \(r^2\) and \(r\ge2\). Summing and using (3) yields \[(1/2-p) E_*\le 2\sqrt{D W_1}-pD+2\sqrt{E_* C W_2}.         \tag{7}\] The use of levels allows the same weighted difference term to appear in (6) and (7).

\subsection{Solving the two inequalities}

Take \[u=\sqrt{W_1/D},\qquad z=\sqrt{W_2/D},\qquad
       y=\sqrt{C E_*/D}.\] Equations (6) and (7), with \(p=1/(16C)\), imply \[(u-p)^2+(z-py)^2\le p^2 y^2,\qquad
 7p y^2\le 2u-p+2yz .\] The first inequality gives \(z\le2py\). It also gives, by taking a scalar product with \((1,y)\), \[2u-p+2yz\le p+2py^2+2py\sqrt{1+y^2}.\] Divide by \(p\) and use \(2y\sqrt{1+y^2}\le(3/2)y^2+(2/3)(1+y^2)\). The result is \(17y^2\le10\), so \(y\le4/5\) and \(z\le1/(10C)\). This proves the lemma. \(\square\)

\section{Bounding the loss and finding a path}

Apply Lemma \ref{lem:pass} to both passes for a fixed root \(x\). Superscripts \(F,G\) on the maxima or the sums distinguish the passes. From \(F_u\le m_v^F+|\Delta^F|\) and \(G_v\le m_v^G\), (3) and Cauchy--Schwarz give \[\begin{aligned}
 \sum_{uv} F_u G_v
 &\le C\sqrt{W_2^F W_2^G}
       +\tfrac12\sqrt{E_*^F C W_2^G}\\
 &\le \frac{D}{100C}+\frac{D}{25C}=\frac{D}{20C}.
\end{aligned}                                                    \tag{8}\] The factor \(1/2\) uses \(r\ge2\). The same estimate holds for \(F_v G_u\) by exchanging passes. An isolated root gives zero directly. From (2), summing the degrees \(D\) over the roots, \[\mathbb E K\le \frac{p\bar d}{10 C}.\] By (1) the expected length after erasure is at least \[p\bar d\left(1-\frac1{5C}\right)\ge\frac{\bar d}{20C}.\] This proves the lower bound in Theorem \ref{thm:general}, and hence Theorem \ref{thm:cube}.

To make the procedure deterministic, first select the starting vertex and then the successive move or wait decisions to maintain the conditional expectation of \(M-2K\). This quantity is computable for each trial prefix. Propagate the position probabilities forward and, for each \(x\), the joint probabilities of position and having visited \(x\). The latter follow the same transition up to setting the value at \(x\) equal to the position probability there. The future visit probabilities still use a backward pass. For a move from \(u\) to \(v\), multiply the joint probability at \(u\), the transition probability of this move and the future visit probability at \(v\). Summing over allowed roots gives its expected marks. Fixed transitions can be implemented with probabilities zero or one. The conditional prefix is deterministic, so this computation is equivalent to starting from that prefix. One of the available outcomes always preserves at least the current expectation. All probabilities use polynomially many bits, since a common denominator for the original experiment is \(n(16C)^{|E|}\). A polynomial number of trial passes and the loop erasures finish the construction. \(\square\)

\section{Comparisons, checks and formalization}

\subsection{Related results}
For complete graphs, a recent preprint by P.~Graham \cite{PGraham} claims a sublinear upper bound on the altitude. We have read only its abstract and do not use it. Crick \cite{Crick} reports exact values for $Q_6$ and $Q_8$ in an abstract, which also states that linear growth for unrestricted orders is open. A 2026 conference abstract of Buchanan \cite{Buchanan}, on joint work with Bushaw, Magnan, Rombach and Wagenius, announces results on the altitudes of hypercubes without stating them. We found no written version. None of these results enters our proof.

\subsection{Computation}
The ancillary scripts do not prove the theorems. The script \texttt{anc/check.py} enumerates all move and wait histories of the walk on small instances in exact arithmetic. It compares the expected number of marks with the product formula (2), and it checks the erasure inequality (1) and the bounds of Lemma~\ref{lem:pass}. Its instances include the order of $Q_4$ in \cite[Theorem~15]{Kulamarva}. The script \texttt{anc/stress.py} recomputes the marks by an independent backward recurrence and runs the deterministic algorithm on larger examples. The script \texttt{anc/challenge.py} tests longer schedules numerically and needs NumPy. In all tests the bounds hold with a wide margin, so the tests say little about the best constant.

\subsection{Lean}
The file \texttt{anc/Altitude.lean} contains six theorems used here, proved in Lean~4 without \texttt{sorry} over an arbitrary linearly ordered commutative ring. They are local algebraic steps. The theorems \texttt{injection} and \texttt{peakChange} bound the change of a squared maximum at a root edge and at any other edge. The theorems \texttt{energyIdentity} and \texttt{radialLoss} give the change of the weighted sum behind (7). The theorems \texttt{coupled} and \texttt{farPeak} derive $17y^2\le10$, and that $z\le2py$ or $z=0$, from (6) and (7) in the normalized variables. The random walk, the formula (2), the loop erasure, the levels and the algorithm are not formalized.

\section*{Methodology statement}
This paper is primarily the work of AI systems. OpenAI Codex selected the problem from the literature, found the result, wrote the proofs, the scripts and the Lean file, drafted the text, and reviewed the draft with separate agents. Anthropic's Claude Code then assessed the paper independently, compared it with the source of the question, and looked for errors in every step. It found no mathematical error. It asked for a clear statement that the new bound is weaker than the old ones in moderate dimensions, and a later check found an earlier source for the upper bound. Both are now in the text. Claude Code repeated the literature search and prepared the present version. Philip Youssef directed the project and is responsible for the submission. At the time of submission no human has checked the proofs in detail. An earlier draft was posted at \url{https://github.com/phyous/math} on 31 December 2026, and this version replaces it.

\end{document}